\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\titletxt}{MacNeille cuts of locally free monoids can create second homology in orbit spaces}
\title{\titletxt:\\[3pt]
\large Brown's isotropy sequence under Grothendieck totality}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{10 December 2026}
\hypersetup{pdftitle={MacNeille cuts of locally free monoids can create second homology in orbit spaces: Brown's isotropy sequence under Grothendieck totality},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode and GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
Adjoining finitely generated bounded MacNeille cuts to the prefix order
of a locally free monoid can create integral second homology after
passage to orbits, even when the group completion is free of rank six.
We compute the change for translations and for smooth actions of
permutation groups with a totally aspherical finite-support category in
Grothendieck's sense. Every nontrivial translation stabilizer of a cut is
locally cyclic and embeds in the abelianization of the group completion.
The mixed normalizer acts trivially on it. Brown's isotropy calculation
then has just one possible differential. Its target has one summand per
conjugacy class of nontrivial translation stabilizers, and the next map
is induced by their inclusions. In the rank-six example two explicitly
constructed cuts give a nonzero value of the transgression. The comparison
is an isomorphism in all degrees above two.
\end{abstract}

\section{The homology changed by a cut}
Taking the orbit of a prefix order can turn a newly adjoined cut into
a relation between loops. In the example of
Proposition~\ref{prop:fork}, two such loops represent the words
$a^2b^2$ and $ab$. They have distinct translation stabilizers,
but their classes in the abelianization are proportional. This produces
an infinite cyclic subgroup in second homology starting from a space
homotopy equivalent to a graph.

We use MacNeille's order on cuts \cite[Definitions~11.1, 11.4--5 and
Theorem~11.7, pp.~443--444]{MN}, restricted to expressions with finitely
many principal terms. Write $N$ for the nerve, with a monoid viewed as
a one-object category. We compose words in path order.
\begin{definition}\label{def-col-cut-system}
A monoid $S$ is \emph{locally free} if every finite subset lies in
a free submonoid on finitely many generators. For such an $S$, put
$K=S^{\mathrm{gp}}$ and order $K$ by $a\leq b$ when $a^{-1}b\in S$;
the facts making this a partial order are proved below. Denote this
poset by $P$.

A \emph{bounded cut} is a pair $(D,U)$ of nonempty subsets of $P$
such that $D=U^l$ and $U=D^u$, where superscripts denote common
lower and common upper bounds. Order cuts by inclusion of $D$.
Identify $a\in P$ with $(\mathord\downarrow a,\mathord\uparrow a)$.
Let $T$ be the closure of these principal cuts under finite
nonempty meets having a common lower bound and finite nonempty
joins having a common upper bound. Each element of $T$ therefore
has a finite expression in principal cuts.
\end{definition}
Let $G$ act on a nonempty set $M$ by permutations, with $G$
a subgroup of $\operatorname{Sym}(M)$ in the pointwise topology.
Let $\mathcal K$ be an invariant family of finite subsets, cofinal
among finite subsets. Its \emph{support
category} $A$ has the nonempty members as objects. Arrows $B\to D$ are
restrictions of $g\in G$ with $gB\subseteq D$.
Write $G_B$ for the pointwise stabilizer of $B$.
We use Grothendieck's total asphericity
\cite[XII, V.2.3, Definition~1, p.~63]{Groth} in the action form
\cite[Proposition~2.3 and Remark~2.4, p.~4]{Prior}.
A connected nonempty category is \emph{total} if each connected component
of the category of elements of every covariant set functor has weakly
contractible nerve. For $L:A\to\mathbf{Set}$ that category has objects
$(a,x)$, $x\in L(a)$, and arrows $f:a\to b$ with $L(f)x=y$.
\begin{theorem}[The cut-stabilizer comparison]\label{thm-col-cut-comparison}
Suppose the support category $A$ is total. Let
$S$ be a locally free monoid with a smooth $G$-action, meaning
that each element has open stabilizer. The action by monoid automorphisms extends to
$K=S^{\mathrm{gp}}$, and $H=K\rtimes G$ acts on $P$ by $(k,g)x=k\,g(x)$, and hence on $T$.
Let $\mathcal C$ be the set of distinct nontrivial translation
stabilizers $K_c$, for $c\in T$, and put
\[
 A_{\mathrm{cut}}=\bigoplus_{[C]\in\mathcal C/H}C,
 \qquad \Gamma=K_G,
 \qquad X=|(NS)/G|,\quad Y=|NT/H|.
\]
Here $K_G$ is the quotient group by the normal subgroup generated
by $g(k)k^{-1}$; all quotients of simplicial sets are degreewise
orbit quotients. The groups $C$ are torsion-free locally cyclic
abelian groups. The inclusion of principal cuts induces
isomorphisms $H_i(X;\Z)\to H_i(Y;\Z)$ for $i\geq3$ and an
exact sequence
\begin{align*}
0&\longrightarrow H_2(X;\Z)\longrightarrow H_2(Y;\Z)
 \xrightarrow{d_2}A_{\mathrm{cut}}\\
 &\longrightarrow\Gamma_{\mathrm{ab}}
 \longrightarrow H_1(Y;\Z)\longrightarrow0.
\end{align*}
Choose one representative $C$ of each $H$-conjugacy class. The map from its summand is induced by
$C\hookrightarrow K\to K_G$. The map $d_2$ is the transgression
of the bisimplicial complex defined in the proof. The comparison is natural for homomorphisms of the acting groups
and compatible equivariant maps of the principal and cut posets induced
on principal points by the monoid homomorphism.
\end{theorem}
Here $NP/K=NS$ by taking successive increments, so $X$ is the orbit
space of the principal order. The theorem compares it with the cut orbit
space $Y$. It requires a map on cuts to assert naturality; arbitrary
substitutions of words need not preserve conditional joins and meets.
For $G=1$ the support hypothesis is automatic (take a one-point $M$).
Here $BS\simeq BK$ and $K$ is a filtered union of finitely generated
free subgroups by Lemma~\ref{lem-col-locally-free-monoids}.
Group homology commutes with this union by the bar complex, so
$H_n(BS;\Z)=0$ for $n\ge2$. In particular
\[
 H_2(Y;\Z)\cong\ker\!\left(
 \bigoplus_{[C]\in\mathcal C/K}C\longrightarrow K_{\rm ab}\right),
 \qquad H_n(Y;\Z)=0\quad(n\ge3).
\]
For a nonabelian free group of finite rank, Weiermann obtained infinite-rank
second homology by coning off \emph{all} maximal cyclic subgroups
\cite[Example~3.24, p.~43]{Wei}. The cut construction selects its own
family: the next proposition realizes two specific subgroups as stabilizers
of bounded joins in a single prefix order.

\begin{proposition}\label{prop:fork}
There is an increasing union $S$ of rank-six free monoids with
$S^{\mathrm{gp}}=F_6$ such that $H_2(BS;\Z)=0$ and $H_2(|NT/F_6|;\Z)$
contains an infinite cyclic subgroup. A generator of this subgroup
transgresses to $(1,-2)$ in two specified infinite cyclic cut summands,
with zero component in every other summand.
\end{proposition}
\begin{proof}
In the free group on $a,b,x_1,y_1,x_2,y_2$ put $w_1=a^2b^2$ and
$w_2=ab$. For $n\ge0$ use the basis
\[
 a,\ b,\ x_1w_1^{-n},\ y_1w_1^{-n},\
 x_2w_2^{-n},\ y_2w_2^{-n}.
\]
It is a free group basis since the four right multiplications can be
undone while fixing $a,b$. Its positive monoid $S_n$ lies in $S_{n+1}$:
each moving generator is its successor followed by $w_i$. Thus $S=\bigcup
S_n$ is locally free, and its group completion is the fixed free group
because all the transition maps of group completions are isomorphisms.

In the prefix order of $S_n$ the two points $x_i^{-1},y_i^{-1}$ have
join $w_i^{-n}$. The finite tree calculation is
\[
 x_i^{-1}\ \xrightarrow{\;x_iw_i^{-n}\;}\ w_i^{-n}\
 \xleftarrow{\;y_iw_i^{-n}\;}\ y_i^{-1},
 \qquad
 w_i^{-(n+1)}\ \xrightarrow{\;w_i\;}\ w_i^{-n}.
\]
The two incoming edges have distinct labels in the $n$th basis. In its
Cayley tree the paths to any common upper bound must merge at their
common neighbour: their first meeting lies on the unique two-edge path
between their sources. In the limit any two comparisons witnessing a
common upper bound are already present at one stage. Thus the upper
side of the cut $c_i=x_i^{-1}\vee y_i^{-1}$ is precisely
$\bigcup_{n\ge0}\uparrow w_i^{-n}$, with upper sets taken in $P$.
Left multiplication by $w_i$ preserves this union in both directions.
It fixes $c_i$, which is nonprincipal because translations act freely
on principal points.

Lemma~\ref{lem-col-cut-stabilizers} identifies $K_{c_i}$ with the
centralizer of $w_i$. Both cyclic words are root-free. A cyclically
reduced proper power repeats a shorter cyclic block, whereas
$aabb$ has neither period one nor period two, and $ab$ has no period one.
Thus $K_{c_i}=\langle w_i\rangle$. These groups are nonconjugate:
conjugacy would identify their generators up to inversion, preserving
cyclically reduced length. In the abelianization $[w_1]=2[w_2]$.
The indicated $(1,-2)$ therefore generates an infinite cyclic subgroup
of the kernel of the stabilizer map, regardless of any further cut
orbits. By Lemma~\ref{lem-col-locally-free-monoids}, $BS\simeq BF_6$,
which is a wedge of six circles. Exactness makes the transgression an
isomorphism onto this kernel, proving the assertion.
\end{proof}

\paragraph{Relation with group actions on complexes.}
Brown groups simplices by their isotropy and computes the resulting
homology by a double complex \cite[\S5, (5.1)--(5.4), pp.~31--32]{Brown}.
For translations alone there is a second description. Let $\mathcal F$
consist of the trivial group and the subgroups of the $K_c$.
The fixed-space and normalizer results on
pp.~\pageref{lem-col-cut-stabilizers}--\pageref{lem-col-fixed-cut-spaces}
make $|NT|$ a model for $E_{\mathcal F}K$.
The change-of-family pushout of L\"uck and Weiermann
\cite[Theorem~2.3 and Corollary~2.8, pp.~5--7]{LW}
then forms $|NT|/K$, up to homotopy, by coning off one $BC\to BK$ for
each conjugacy class of maximal members $C$. Indeed their upper left
corner is induced from $EC$ and the lower left from a point, since
$N_K(C)=C$. This recovers the translation case once the cut groups and
fixed sets have been determined. For the affine action of $K\rtimes G$
a simplex stabilizer can also project nontrivially to $G$. On
p.~\pageref{lem-col-mixed-fibres} we compute its orbit on principal
tuples. Totality makes its homology depend on the translation subgroup
alone. The relative calculation concerns ordinary orbits in both
variables.
\section{The principal order}

\begin{lemma}[Filtered free monoids]\label{lem-col-locally-free-monoids}
A filtered colimit of free monoids is locally free. For a locally
free monoid $S$, the map $S\to K=S^{\mathrm{gp}}$ is injective,
$S$ has no nontrivial units, $K$ is locally free as a group, and
\[
 S\cap[K,K]=\{1\}.
\]
Every fixed submonoid $S^U$, for any group $U$ acting on $S$, is
locally free. The nerve map $NS\to NK$ is a weak equivalence,
and the order nerve $NP$ is contractible.
\end{lemma}
\begin{proof}
The finite defect theorem bounds the rank of the free hull of a noncode
\cite[Theorem~6.2.1, pp.~179--180]{Words}. We use the following
prefix-reduction argument, which also keeps track of fixed suffixes under
an arbitrary group action. It applies to arbitrary
transition maps. A list of words in a free monoid lies in a
free submonoid generated by at most as many words. Remove empty
words and repetitions. Whenever one current word is a proper
prefix of another, replace the longer word by its remaining
suffix. The old list lies in the monoid generated by the new
one, and total word length decreases. The process ends with a
prefix code, which freely generates. If the original list was
not a code, the number of generators must decrease: otherwise
each replacement is, on formal free groups, an invertible Nielsen
substitution replacing one generator by the product of two
different generators. Their composite followed by the final
prefix-code map would make the original list a code.

Given finitely many elements of a filtered colimit, choose among
their finite free envelopes at stages one with least rank. If
that envelope failed to inject at a later stage, the reduction
just proved would give a free envelope of smaller rank containing
representatives of the same elements. Hence it injects into the
colimit. This proves local freeness. Conversely, the finite-rank
free submonoids of a locally free monoid form a filtered family:
their finite bases lie together in a third such submonoid. Their
union is $S$.

Group completion preserves colimits. Equality of two positive
words in a filtered colimit of free groups is witnessed at a
later stage, where equality of positive words is already equality
in the free monoid. This proves $S\hookrightarrow K$. The same
finite-stage argument applied to $st=1$ proves absence of units.
If $s\in S$ vanishes in $K_{\mathrm{ab}}$, the vanishing is
witnessed at a free-group abelianization stage. Its nonnegative
letter-count vector is zero, so its positive word is empty.

A finitely generated subgroup of $K$ comes from a finitely
generated subgroup at one free-group stage. Subsequent images are free by the Nielsen--Schreier theorem \cite{Schreier}: a subgroup of a free group acts freely
on its Cayley tree and is the fundamental group of the quotient graph.
The images have bounded finite rank. Choose a stage of least
image rank. Every later map between these images is a surjection
of free groups of the same finite rank, hence is injective.
For completeness, this last Hopfian property follows from
residual finiteness: a nonempty reduced word acts nontrivially
on a finite permutation set by completing the partial letter
bijections along its reduced path. In a finitely generated
residually finite group, a surjective endomorphism permutes,
by preimage, the finite set of normal subgroups of any fixed
finite index. A separated nontrivial kernel element contradicts
periodicity of this permutation. The stable free image therefore
embeds in the colimit and is the subgroup generated by our chosen
elements. This proves that $K$ is locally free.

For a finite subset of $S^U$, work inside a finite free submonoid
of $S$ containing it and run the prefix reduction. Every suffix
extracted from two $U$-fixed elements remains $U$-fixed, by
cancellation in $S$. Its final prefix code thus freely generates
a submonoid of $S^U$ containing the original finite subset.
This assertion does not require the map $(S^U)^{\mathrm{gp}}\to K$
to be injective.

Dwyer and Kan prove that the nerve of a free category retracts up
to homotopy to its graph of generators, filtering by total length of
composites \cite[\S2.8 and Propositions~2.9, 3.7, pp.~271--272]{DK}.
For a free monoid, its classifying space is homotopy equivalent
to the graph with one loop per free generator. One way to see
this is to lift to the free group's directed Cayley tree:
a comparable chain follows a unique directed edge path, and
subdividing that path identifies the order nerve, up to homotopy,
with the tree. Equivalently, composing adjacent edges in a word
subdivision contracts each simplex of the nerve to its generating
path. It follows that the map to the free-group nerve is a weak
equivalence. Nerves commute with filtered colimits, and filtered
colimits preserve weak equivalences of simplicial sets, as checked
on finite simplicial sphere and disk diagrams. Thus $NS\to NK$
is a weak equivalence in general.

A chain $k_0\leq\cdots\leq k_n$ is specified by $k_0$ and
the increments $k_{i-1}^{-1}k_i\in S$. Consequently $NP/K=NS$,
and this is the regular covering corresponding to the group
completion. The poset is connected because $S$ generates $K$
as a group. Since $NS\simeq NK$, its lifted cover $NP$ is
contractible. Finally absence of units proves antisymmetry of
the order in Definition~\ref{def-col-cut-system}.
\end{proof}
\begin{lemma}[Geometry of bounded cuts]\label{lem-col-cut-geometry}
The principal order has chain intervals and interpolation:
if $a_1,a_2\leq b_1,b_2$, some $z$ satisfies
$a_1,a_2\leq z\leq b_1,b_2$. Every interval in the bounded-cut
completion is a chain. For a nonprincipal cut $(D,U)$, either
$D$ is directed upwards or $U$ is directed downwards. Moreover
$NP\to NT$ is a weak equivalence.
\end{lemma}
\begin{proof}
Lift a finite family of elements and positive inequalities to
a free-group stage. A comparable interval in its directed
Cayley tree is a directed path. This proves chain intervals;
the meeting point of the two lower-to-upper paths proves
interpolation. The resulting order relations survive passage
to $K$, without any assumption that the group-stage map is
injective.

For a nonprincipal cut $c=(D,U)$ and $d\in D,u\in U$, every
principal point of $[d,u]$ lies in $D\cup U$. If $p$ belonged
to neither, choose $d'\in D$ with $d'\nleq p$ and $u'\in U$
with $p\nleq u'$. Interpolate $d,d'\leq u,u'$ to obtain $z$.
The points $p,z$ lie in the chain interval $[d,u]$. Either
$p\leq z\leq u'$ or $d'\leq z\leq p$, a contradiction.
The sets $D,U$ are disjoint, since a point in both would make
the cut principal.

If $D$ is not directed, choose $d_1,d_2\in D$ with no common
upper bound in $D$. For $u_1,u_2\in U$, interpolation gives
$d_1,d_2\leq z\leq u_1,u_2$. Separation just proved places
$z$ in $D$ or $U$; the first alternative is impossible.
Thus $U$ is codirected.

Suppose incomparable cuts $c,e$ lie between principal bounds
$a,b$. Choose $x\in D_c\setminus D_e$ and
$y\in D_e\setminus D_c$, and choose $u\in U_e$ with
$x\nleq u$ and $v\in U_c$ with $y\nleq v$. Interpolate
\[
 a,x\leq p\leq b,v,\qquad a,y\leq q\leq b,u.
\]
Comparability of $p,q$ in $[a,b]$ contradicts respectively
$x\nleq u$ or $y\nleq v$. Every bounded cut interval has
principal external bounds, so all such intervals are chains.

We shall also use a separation consequence. If $c<e$ are
nonprincipal and $D_e$ is directed, some principal $p$ satisfies
$c\leq p\leq e$. Choose $x\in D_e\setminus D_c$,
$a\in D_c$, and $p\in D_e$ above $a,x$. For $b\in U_e$,
separation by $c$ in $[a,b]$ forces $p\in U_c$, proving the
claim. Dually the same conclusion holds if $U_c$ is codirected.

Let $Q$ be any full subposet of bounded cuts containing $P$,
and adjoin a nonprincipal $c$. If $D_c$ is directed, principal
points below $c$ are cofinal above $Q_{<c}$. For a nonprincipal
$e<c$ use the preceding separation argument; for a principal
$e<c$ use $e$ itself. They form a directed family, so $Q_{<c}$
is directed. If $D_c$ is not directed, the dual argument makes
$Q_{>c}$ codirected. One factor of the vertex link
\[
 N(Q_{<c})*N(Q_{>c})
\]
is therefore contractible. Adjoining the cone on this link is
a weak equivalence. Well-order the elements of $T\setminus P$
and adjoin them successively. Every finite sphere, disk and
homotopy diagram occurs at a bounded stage, so the transfinite
composite is a weak equivalence. This proves the last assertion.
\end{proof}
\begin{lemma}[Translation stabilizers]\label{lem-col-cut-stabilizers}
Every nontrivial $K_c$ is a root-closed maximal locally cyclic
subgroup of $K$, and $K_c\to K_{\mathrm{ab}}$ is injective.
Distinct such subgroups have trivial intersection, and
$N_K(K_c)=K_c$.
\end{lemma}
\begin{proof}
Let $1\ne h\in[K,K]$. A principal point cannot be comparable
with its distinct translate by $h$, because the corresponding
positive conjugate of $h$ or $h^{-1}$ would contradict
$S\cap[K,K]=\{1\}$. If a nonprincipal cut satisfies $c<hc$,
Lemma~\ref{lem-col-cut-geometry} gives a principal point
$c\leq p\leq hc$: either $D_c$ is directed, so is $D_{hc}$,
or $U_c$ is codirected. Translating gives $hc\leq hp$ and
therefore $p\leq hp$, the same contradiction. The reverse
comparison is identical. Thus no distinct $h$-translates of
cuts are comparable.

Suppose now that $h$ fixes $c$. If $D_c$ is directed, take a
principal $a<c$ and form $j=a\vee ha\leq c$. The two points
$a,ha$ are incomparable. The cuts $j,hj$ lie in the chain
interval $[ha,c]$ and hence must be equal. The cut $j$ is not
principal, since $h$ acts freely on principal points. Its lower
set is not directed: otherwise a principal common upper bound
of $a,ha$ below $j$ would make their join principal. Hence
$j<c$, and the separation consequence in the preceding lemma
gives a principal $p\in[j,c]$. Both $p$ and $hp$ lie in this
chain interval, again a contradiction. If $D_c$ is not directed,
apply the dual argument to $a\wedge ha$ above $c$ using the
codirected set $U_c$. Thus $K_c\cap[K,K]=1$. The map to
abelianization is injective, so $K_c$ is abelian. Each finitely generated subgroup of $K_c$ is free and abelian,
hence cyclic and torsion-free.

We prove root closure by a positive-word observation. In a free
group, if $v$ and $vt^n$ are positive words, then $vt^j$ is
positive for $0\leq j\leq n$. Cancel their longest common
positive prefix, writing $v=ua$, $vt^n=ub$, so $t^n=a^{-1}b$.
Remove the longest common suffix $r$ of $a,b$, writing
$a=a'r,b=b'r$. If both $a',b'$ are nonempty, the cyclically
reduced word $a'^{-1}b'$ has exactly two sign changes. For
$n\geq2$ it cannot be an $n$th power of a mixed-sign cyclic
word, which would have at least $2n$ sign changes. Thus either
$a'$ is empty and $t=r^{-1}wr$, $b'=w^n$ with $w$ positive,
or $b'$ is empty and $t=r^{-1}w^{-1}r$, $a'=w^n$. In the two
cases the intermediate positive words are respectively
$uw^jr$ and $uw^{n-j}r$. The cases $n=1$ and $t=1$ are immediate.
Finite-stage lifting proves the observation for $S\subset K$.
It follows that, for fixed $h,a,b\in K$, the set
\[
 \{j\in\Z:h^ja\leq b\}
\]
is an interval: the corresponding positive expressions
$a^{-1}h^{-j}b$ differ by powers of a fixed conjugate of $h$.
If $h^n$ fixes a cut $(D,U)$, the inequalities $d\leq u$ and
$h^nd\leq u$, for $d\in D,u\in U$, imply $hd\leq u$.
Applying the same argument to $h^{-1}$ gives $hD=D$, so $h$
fixes the cut.

In a free group a nonidentity element acts by translation on its
unique axis in the Cayley tree. A commuting element preserves the axis
and its orientation, and its signed displacement determines it, since
the action on vertices is free. Thus the centralizer is cyclic. Now for
$1\ne h\in C=K_c$, its centralizer in $K$ is locally cyclic:
any finite subset together with $h$ lies in a finite-rank free
subgroup, whose centralizer of $h$ is cyclic. Thus any element
$z$ of this centralizer has a nonzero power equal to a power
of $h$. Root closure gives $z\in C$. Hence $C=Z_K(h)$.
This proves maximality and trivial intersections. For $x\in N_K(C)$,
the elements $xhx^{-1}$ and $h$ lie in $C$ and have the same image
in $K_{\mathrm{ab}}$. Injectivity on $C$ makes them equal. Hence
$x\in Z_K(h)=C$, giving $N_K(C)=C$ even for a noncyclic $C$.
\end{proof}
\begin{lemma}[Fixed cut spaces]\label{lem-col-fixed-cut-spaces}
If a group $L$ acts by order automorphisms on $T$ and $T^L$
is nonempty, then $N(T^L)$ is weakly contractible. If a subgroup
$J\leq H$ fixes a principal point, then $NT/J$ is contractible.
\end{lemma}
\begin{proof}
We use chain intervals, conditional finite meets and joins, and
simple connectivity from Lemma~\ref{lem-col-cut-geometry}.
A finite family of comparable intervals has pairwise intersections
\[
 [a,b]\cap[c,d]=[a\vee c,b\wedge d]
\]
whenever the intersection is nonempty. Split the intervals at
their endpoints and the endpoints of these intersections.
Their distinct pieces have a finite incidence graph. That graph
has no cycle. Otherwise choose a simple cycle and combine
successive pieces with the same orientation. At each remaining
peak the vertex is the join of its two neighboring vertices:
a smaller common upper bound would belong to both pieces,
contradicting the splitting. At each valley it is their meet.

Such a reduced alternating cycle cannot bound a disk in $NT$.
A proposed disk uses finitely many vertices. The order complex
on this finite induced subposet collapses to its Hasse graph,
because every interval is a chain: each comparable edge has a
unique saturated refinement, and each higher simplex lies on
that same refined path. Explicitly, on each maximal chain identify
the successive vertices with successive integers on a real interval.
The linear map taking barycentric coordinates to their weighted
mean retracts the simplex onto its broken edge path; the straight-line
homotopy in the simplex is compatible on overlaps, since the saturated
path between common vertices is unique. Expand the cycle edges along these
chains. At a peak or valley there is no cancellation, by the
join or meet property just proved. A nonempty reduced closed
path in a graph cannot be null-homotopic, contradicting simple
connectivity of $NT$. Thus a finite connected union of intervals
is a tree of chain segments. It is also order-convex: adding
an interval between comparable points already in the tree
cannot add another route, since the enlarged incidence graph
must again be a forest.

Every finite zigzag consequently determines a unique segment
route between its endpoints. A finite set of $L$-fixed vertices
has a well-defined finite connecting tree. Its branch points
and direction-changing points are determined by routes between
fixed endpoints, so are fixed. Between consecutive such points
the fixed vertices form a chain containing both endpoints.
The nerve of their union contracts as a finite tree: send the
interior points of each segment to its lower endpoint, fixing
both endpoints. This is order-preserving, and its pointwise
inequality with the identity supplies the homotopy. The image
has the indicated finite tree as its Hasse graph. Every finite
sphere in $N(T^L)$ lies in such a contractible fixed connecting
tree; hence $N(T^L)$ is connected with all homotopy groups zero.

If $J$ fixes a principal point, every subgroup $L\leq J$
has nonempty contractible fixed space. The order nerve has a
cellular $J$-action without simplex inversions. Construct a
$J$-equivariant contraction to the fixed point cell by cell:
on a cell with isotropy $L$, its extension problem is in the
contractible fixed space $|NT|^L=|N(T^L)|$. Passing to the
quotient gives the last assertion.
\end{proof}
\section{Support categories and affine stabilizers}
Two consequences of totality will be used. For a strict simplicial
diagram $D$ on a total category $J$, the augmentation
$\hocolim_J D\to\colim_J D$ is a weak equivalence. Indeed, in simplicial
degree $q$, the simplicial replacement is the nerve of the category of
elements of $D_q$. Its map to its discrete set of components is a weak
equivalence. Taking diagonals preserves these degreewise equivalences
\cite[IV, Proposition~1.7, p.~199]{GJ}. Also, a connected component
of a category of elements of a set functor on $J$ is total: replace a
functor on that component by empty fibers on the other components, and
over an object of $J$ take the disjoint union of the values over its
labels. The two successive element constructions give the single
category of elements of this union functor.
\begin{lemma}[Open discrete quotients]\label{lem-col-no-open-quotients}
Under the hypotheses of Theorem~\ref{thm-col-cut-comparison},
every continuous homomorphism from an open subgroup of $G$
to a discrete group is trivial. Every normalizer $N_H(C)$,
for $C\in\mathcal C$, centralizes $C$.
\end{lemma}
\begin{proof}
Let $q:U\to D$ be such a homomorphism. Its kernel is open in
$G$, so choose a nonempty finite support $A_0$ with
$G_{A_0}\subseteq\ker q$. Define a set functor by
\[
 L(B)=\{gU:\text{some }u\in U\text{ satisfies }guA_0\subseteq B\}.
\]
An embedding extended by $h$ sends $gU$ to $hgU$. This is
well-defined: the difference of two extensions fixes $B$ and
therefore lies in $gUg^{-1}$ when $guA_0\subseteq B$.
The category of elements is equivalent to the full category
$J_U$ whose objects are finite supports containing some $uA_0$
and whose arrows are restrictions of elements of $U$. Its
objects have common successors by inclusion. Totality makes
$BJ_U$ contractible. It also makes $J_U$ total: a set functor
on a category of elements is flattened by taking the coproduct
over its elements, as above.

Send an arrow of $J_U$ represented by $u$ to $q(u)$. This is
well-defined since every object stabilizer lies in a conjugate
of $G_{A_0}$ by an element of $U$. For any $u\in U$, choose
a common finite successor $B$ of $A_0,uA_0$. The loop
\[
 A_0\xrightarrow{u}uA_0\longrightarrow B\longleftarrow A_0
\]
maps to $q(u)$. Since $\pi_1(BJ_U)=0$, all $q(u)$ are trivial.

By Lemma~\ref{lem-col-cut-stabilizers}, the kernel of
$N_H(C)\to G$ is $C$. Its image $U$ is open: if $C=K_c$,
the stabilizer of the finite expression for $c$ gives an open
subgroup of $G$ inside that image. Conjugation on $C$ factors
through $U$. The automorphism group of a nonzero torsion-free
locally cyclic group is discrete for pointwise convergence,
because fixing one nonzero element forces the identity.
For $1\ne h\in C$, intersect the open subgroup preserving the chosen
expression for $c$ with the open stabilizer of $h$. Above this
intersection the lifts $(1,g)$ fix $h$, so the kernel contains an
open subgroup. The homomorphism to discrete $\operatorname{Aut}(C)$
is therefore continuous, and the first assertion makes it trivial.
\end{proof}

\begin{lemma}[Group completion after orbits]\label{lem-col-orbit-completion}
The canonical map $\eta:(NS)/G\to(NK)/G$ is a weak equivalence.
\end{lemma}
\begin{proof}
For a finite support $B$, set $S_B=S^{G_B}$. Embeddings act by
any extending automorphism, independently of the extension.
Each $S_B$ is locally free by
Lemma~\ref{lem-col-locally-free-monoids}. Its nerve maps weakly
equivalently to the nerve of its abstract group completion.
The filtered colimits of these monoids and groups along actual
inclusions of supports are $S$ and $K$. Degreewise one has
\[
 \colim_A NS_B=(NS)/G,\qquad
 \colim_A N(S_B^{\mathrm{gp}})=(NK)/G.
\]
Indeed every finite tuple has a common support, and every
$G$-identification is witnessed by an embedding followed by a
common larger support. The same argument for the second equality
uses the filtered group colimit, without requiring any individual
$S_B^{\mathrm{gp}}\to K$ to be injective. For a total category,
ordinary colimit of simplicial-set diagrams computes their
homotopy colimit by the simplicial replacement above.
It therefore preserves the objectwise weak equivalences above.
\end{proof}

\begin{lemma}[Homology of simplex stabilizers]\label{lem-col-mixed-fibres}
Let $Q$ be the nerve of the chaotic category on $K$, so
$Q_n=K^{n+1}$, and let $E$ be the stabilizer in $H$ of a simplex
of $NT$. Put $C=E\cap K$. Then
\[
 H_0(Q/E;\Z)=\Z,\qquad H_1(Q/E;\Z)=C,\qquad
 H_q(Q/E;\Z)=0\quad(q\geq2).
\]
The middle identification is induced by $Q/C\to Q/E$.
It is natural for inclusions and conjugations of simplex
stabilizers. If $C=1$, the space $Q/E$ is weakly contractible.
\end{lemma}
\begin{proof}
If $C\ne1$, all vertices of the simplex have the same
translation stabilizer $C$, by the maximality and intersection
assertions of Lemma~\ref{lem-col-cut-stabilizers}. Thus
$E\subseteq N_H(C)$, and $C$ is central by
Lemma~\ref{lem-col-no-open-quotients}. Write $U$ for the open
image of $E$ in $G$. Choose $A_0$ such that $(1,G_{A_0})\leq E$;
this is possible because the vertices are finite expressions in
elements with open stabilizers. Form the total contractible
category $J_U$ from the preceding proof.

The extension $1\to C\to E\to U\to1$ has a continuous
splitting $s_B$ over each $G_B$ for $B\in J_U$. Choose
$uA_0\subseteq B$, lift $u$ to $E$, conjugate the given splitting
over $G_{A_0}$ and restrict. Any two such splittings differ by
a continuous homomorphism $G_B\to C$, because $C$ is central;
Lemma~\ref{lem-col-no-open-quotients} makes them equal. Each
$s_B(G_B)$ fixes a principal point, namely the image of $1$
under the chosen lift.

Let $K_B$ be its nonempty set of fixed principal points. The
central group $C$ acts freely on $K_B$. Set
$F(B)=Q(K_B)/C$, where $Q(K_B)$ is the chaotic nerve on $K_B$.
This is a $K(C,1)$. For an embedding $B\to D$ extended by
$u\in U$, choose a lift $h\in E$ and use $k\mapsto h k$,
where this denotes the affine $H$-action on $K$. Uniqueness
of local splittings gives
\[
 s_D(v)=h\,s_B(u^{-1}vu)\,h^{-1}\qquad(v\in G_D),
\]
so this maps $K_B$ into $K_D$. Changing the lift multiplies
by $C$. Changing the extension multiplies by a local-splitting
element fixing $K_B$, together with an element of $C$.
Consequently $F$ is a well-defined simplicial diagram on $J_U$.
All its maps induce the identity on the canonically identified
$H_1=C$. Its higher homology vanishes because a torsion-free
locally cyclic group is a filtered union of infinite cyclic
groups, and group homology commutes with filtered unions.

Its degreewise colimit is $Q/E$. Given a finite tuple of principal points, choose $B$
containing $A_0$ and finite supports for all entries of the tuple.
Over $G_B$ the section $g\mapsto(1,g)$ fixes that tuple, and is
$s_B$ by uniqueness. Thus the tuple lies in $K_B$ in every coordinate. If $h\in E$ above $u\in U$ sends a tuple supported on $B$ to one
supported on $D$, take a support containing $uB\cup D$.
The restrictions of $u$ from $B$ and of the identity from $D$
identify their images there. This gives exactly the orbit relations. Totality gives
\[
 Q/E\simeq\hocolim_{J_U}F.
\]
Filtering the simplicial replacement by support-chain degree gives
in bidegree $(p,q)$, after fiber homology, a copy of $H_q(BC;\Z)$
for every nondegenerate support chain of length $p$. All face maps
on coefficients are identities (with the usual alternating signs).
Since $BJ_U$ is contractible, the next page is concentrated in
column zero and gives the asserted homology. At each support the map
$Q(K_B)/C\to Q/C$ is the usual equivalence of free contractible
$C$-models. Hence the identification of $H_1$ is induced by
$Q/C\to Q/E$ and carries no arbitrary automorphism of $C$.
The construction also verifies the stated naturality. When
$C=1$, each $F(B)$ is contractible, so the same homotopy-colimit
argument proves weak contractibility.
\end{proof}
\section{The coefficient row and the transgression}

\begin{lemma}[The cut coefficient complex]\label{lem-col-cut-coefficient-row}
For $C\in\mathcal C$, the simplicial orbit space
$N(T^C)/N_H(C)$ is weakly contractible. The chain complex on
simplex orbits of $NT/H$ with coefficient $K_\sigma$ at a
simplex $\sigma$ has homology $A_{\mathrm{cut}}$ in degree zero
and zero in positive degrees.
\end{lemma}
\begin{proof}
Put $N=N_H(C)$ and choose $c_0$ with $K_{c_0}=C$. The central
extension $N\to U\subseteq G$ has the unique local splittings
$s_B$ on the total category $J_U$ used above, now choosing
$A_0$ to fix the finite expression for $c_0$. Consider
\[
 B\longmapsto N\bigl((T^C)^{s_B(G_B)}\bigr).
\]
Lifts of an embedding differ by $C$, which acts trivially on
$T^C$, so this is a well-defined diagram. Each fixed subposet
is nonempty: the conjugate local splitting fixes the corresponding
translate of $c_0$. Lemma~\ref{lem-col-fixed-cut-spaces} makes
its nerve contractible. Every finite chain in $T^C$ is fixed
by a sufficiently small local splitting, since its stabilizer
contains $(1,V)$ for an open $V$, and uniqueness identifies the
restriction with $s_B$. The same finite-support calculation
as in Lemma~\ref{lem-col-mixed-fibres} identifies the colimit
with $N(T^C)/N$. Totality and contractibility of $J_U$ prove
the first assertion.

A simplex has nonzero $K_\sigma$ exactly when all its vertices
have one common nontrivial maximal locally cyclic stabilizer
$C$. Those simplices are exactly the simplices of $T^C$.
Two are $H$-equivalent within this set exactly when they are
$N_H(C)$-equivalent, and this normalizer acts trivially on $C$.
The coefficient chain complex therefore decomposes as
\[
 \bigoplus_{[C]\in\mathcal C/H}
 C\otimes_{\Z}C_*\bigl(N(T^C)/N_H(C);\Z\bigr).
\]
Each augmented integral chain complex is split acyclic: it is
an acyclic complex of free abelian groups in nonnegative degrees
with free augmentation target, and its boundary groups are
free. Tensoring with $C$ thus preserves acyclicity. This gives
the claimed homology and explains why repeated occurrences of
one stabilizer group contribute a single summand.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-col-cut-comparison}]
Following the two filtrations in Brown's isotropy argument
\cite[\S5, (5.1)--(5.3), pp.~31--32]{Brown}, use the bisimplicial set
\[
 B_{p,q}=(NT_p\times Q_q)/H
\]
and let $Z$ be the realization of its diagonal. The projections
give $Z\to Y$ and $r:Z\to |Q/H|=|(NK)/G|$. Over a simplex of
$Q/H$, the other-direction fiber is $NT/H_\tau$. The stabilizer of a representing tuple
fixes every entry, so
Lemma~\ref{lem-col-fixed-cut-spaces} makes it contractible.
The degreewise disjoint fiber decomposition and diagonal
realization therefore make $r$ a weak equivalence. The diagonal
map on principal chains induces
\[
 j:X=|NP/H|\longrightarrow Z.
\]
Its composite with $r$ is the group-completion map of
Lemma~\ref{lem-col-orbit-completion}, and its composite with
$Z\to Y$ is the specified inclusion comparison. Thus $j$ is
a weak equivalence.

Take normalized integral chains and first take homology in
the $q$-direction. Lemma~\ref{lem-col-mixed-fibres} gives
\[
 E^1_{p,0}=C_p(NT/H;\Z),\qquad
 E^1_{p,1}=\bigoplus_{[\sigma]}K_\sigma,\qquad
 E^1_{p,q}=0\quad(q\geq2).
\]
Lemma~\ref{lem-col-cut-coefficient-row} then gives
\[
 E^2_{p,0}=H_p(Y;\Z),\qquad
 E^2_{0,1}=A_{\mathrm{cut}},\qquad
 E^2_{p,1}=0\quad(p>0).
\]
This first-quadrant spectral sequence converges to $H_*(X;\Z)$.
Its only possible differential from this page onwards is
$d^2:H_2(Y;\Z)\to A_{\mathrm{cut}}$. The edge filtration gives
the stated isomorphisms in degrees at least three and the exact
sequence with $H_1(X;\Z)$ in the fourth position. The one-vertex
simplicial presentation of $(NS)/G$ gives generators $[s]$,
relations $[s][t]=[st]$, and $[g(s)]=[s]$. Therefore
$\pi_1(X)=K_G=\Gamma$ and $H_1(X;\Z)=\Gamma_{\mathrm{ab}}$.

For a cut $c$ with translation stabilizer $C$, the fiber map $Q/C\to Z$
represents its coefficient summand. Under $r$ it is the quotient
map $Q/C\to Q/H$, which induces $C\hookrightarrow K\to K_G$
on fundamental groups. Moving $c$ inside the contractible fixed
cut orbit space changes nothing on homology. Changing a
conjugacy representative conjugates the subgroup, with trivial
normalizer action. Thus this is exactly the subgroup map in
the statement.

Finally specify $d_2$ on chains. Use total differential
$d_h+(-1)^p d_v$ in bidegree $(p,q)$. Lift a normalized
two-cycle $y$ of $Y$ to a chain $z_{2,0}$ by choosing a
principal tuple in each required fiber. Its horizontal boundary
has zero vertical $H_0$ class, so choose $z_{1,1}$ with
$d_vz_{1,1}=d_hz_{2,0}$. Then $d_hz_{1,1}$ is a vertical
one-cycle in bidegree $(0,1)$. Its vertical $H_1$ class followed
by horizontal $H_0$ is the element $d_2[y]\in A_{\mathrm{cut}}$.
Changing a lift, filler, or representative cycle changes this
element by a vertical or horizontal boundary, as follows
directly from the two commuting differentials. This gives a
well-defined transgression with the indicated sign convention.
All augmentations, edge maps and subgroup identifications are
induced by the given equivariant systems. They prove the stated
naturality.
\end{proof}
\begin{corollary}[Diagrams of free monoids]\label{cor-col-cut-free-diagrams}
Let $F:A\to\mathbf{Mon}$ take values in free monoids with arbitrary
monoid homomorphisms on the arrows of a total support category.
The comparison theorem applies to its colimit $S$ over inclusions of
supports. In particular it applies when the supports are the finite
closed substructures in the ordered strict positive ternary
predimension example with $\delta=2|V|-3|E|$, a predimension in the
sense of Hrushovski \cite{Hrushovski}.
\end{corollary}
\begin{proof}
The inclusions form a directed poset. Its colimit is locally free by
Lemma~\ref{lem-col-locally-free-monoids}. On a representative $[B,z]$,
the formula $g[B,z]=[gB,F(g|_B)z]$ respects enlargement, is
multiplicative and composes according to the group law. Its stabilizer
contains $G_B$. For the stated ordered ternary class use its totality
theorem \cite[Theorem~4.10, p.~15]{Prior}.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, produced the comparison theorem, its supporting results and the abelianization argument for the normalizer. GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra, produced the rank-six example and the present exposition from that text. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}